\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Universal unbiased sparsification and the matroid exchange criterion},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\supp}{\operatorname{supp}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Universal unbiased sparsification]{Universal unbiased sparsification and the matroid exchange criterion}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\begin{document}
\begin{abstract}
For unbiased compression on matroid bases one law minimizes every convex symmetric coordinatewise nondecreasing loss of the output magnitudes. Its sorted absolute output is deterministic and weakly majorized by the mean sorted output of every competitor. We also prove a mean-square stability estimate. Conversely, for an arbitrary support family closed under taking subsets, a common optimum for all these losses exists for every input if and only if the family is a matroid.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & One law minimizes all convex permutation-invariant magnitude losses & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & A converse for arbitrary support families & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & Constant output norm for arbitrary prescribed supports & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & A converse from mass preservation for all nonnegative inputs & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Under structured compression \cite{a,b}, which supports permit unbiased transmission of probabilities at no extra squared error?
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\a/\b/\s in {0/1/7/{1+\sqrt7},6/4/4/{2+2}}{
 \draw[ash] (\x,0)--++(3.65,0);
 \fill[sea!72] (\x+.25,0) rectangle ++(1.5,{.35*\a});
 \fill[rust!75] (\x+1.75,0) rectangle ++(1.5,{.35*\b});
 \node[below] at(\x+1,0){$\a$};\node[below] at(\x+2.5,0){$\b$};
 \node at(\x+1.78,2.96){mass $\s$};}
\node at(4.75,1.4){$8=8$};
\end{tikzpicture}
\caption{Two disjoint allowed pairs with equal squared norm but different mass. The bar heights are squared amplitudes.}\label{fig:key}
\end{figure}
\endgroup
\section{Supporting faces}
Let $\mathcal B$ be a nonempty family of $k$-subsets covering $[n]$, and $P$ the convex hull of their indicators. Require $\E Y=x$ and $\supp Y$ contained in an allowed set on every draw. Thus minimizing squared error amounts to minimizing $\E\|Y\|_2^2$.

For $q\in P$ put $F(q)=\sum_{i:x_i\ne0}x_i^2/q_i$, infinite at a zero denominator.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
The least output second moment is $\min_{q\in P}F(q)$. Every optimum has constant Euclidean norm. In particular the same rule minimizes every increasing convex function of squared output norm in expectation.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Choose a permitted containing set for each outcome and let $q$ be its inclusion vector. Conditional Jensen on inclusion gives the lower bound, with equality precisely when the transmitted coordinate is $x_i/q_i$ on inclusion for $q_i>0$. Conversely decompose any finite-cost $q$ into indicators and use these amplitudes. A finite minimum exists by covering and compactness.

At a minimizer set $z_i=x_i/q_i$ on nonzero input coordinates and zero elsewhere. The directional derivatives give
\[
 \sum_i z_i^2 y_i\le \sum_i z_i^2 q_i=F(q)\qquad(y\in P).
\]
Every indicator used with positive probability must realize equality since their average does. The sum on such an indicator is precisely the squared output norm. Jensen gives the final assertion.
\end{proof}

\section{A criterion from one extra invariant}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
The following are equivalent.
\begin{enumerate}
\item For every $x\ge0$ some optimum has $\sum Y_i=\sum x_i$ almost surely.
\item Every edge of $P$ exchanges one element.
\item $\mathcal B$ satisfies the matroid basis exchange axiom.
\end{enumerate}
Under these conditions every optimum for every real input preserves the multiset of absolute values of its outputs across draws, and hence preserves the input $\ell_1$ norm.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
The equivalence of (2) and (3) is the matroid polytope edge theorem \cite{g}. On the maximizing face of Theorem A every edge exchanges two indices of equal squared amplitude. Its vertices are connected by such edges, so their multisets agree, counting untransmitted zeros as well. The expected sum of absolute amplitudes equals $\sum_i |x_i|$ by conditional equality. For nonnegative inputs this is mass preservation.

Conversely let $A,B$ span an edge exchanging at least two elements on either side. Choose a linear functional $w$ exposing just this edge. Adding a constant to every coefficient leaves the face unchanged, so take all entries positive. We can ensure
\[
 \sum_{i\in A}\sqrt{w_i}\ne \sum_{i\in B}\sqrt{w_i}.
\]
Indeed perturb two entries of $A\setminus B$ by opposite small amounts. The tie remains and all other inequalities stay strict. The varying sum is strictly concave in the perturbation.

Set $z_i=\sqrt{w_i}$, $q=(\ind_A+\ind_B)/2$, $x_i=q_i z_i$, and $M=w(A)=w(B)$. Every permitted output on a containing set $D$ satisfies
\[
 2z^T Y-\|Y\|^2\le w(D)\le M .
\]
Since $z^Tx=M$, the second moment is at least $M$, attained by equal mixing of the two restricted vectors. Equality forces $D=A$ or $B$ and $Y=z\ind_D$ coordinatewise. The mean forces both draws. Their masses differ.
\end{proof}\begin{corollary}\label{cor:extra}
Fix a real matrix $H$. For every nonnegative input an optimum preserving both total mass and $HY=Hx$ exists if and only if the family is matroidal and columns of $H$ agree at every pair exchanged along an edge.
\end{corollary}
\begin{proof}\phantomsection\label{pf:cor:extra}
Along a maximizing edge the two nonnegative amplitudes coincide. Equal columns therefore preserve the image throughout the face. For necessity expose an exchange edge with positive weights and use the midpoint construction from the proof. The two forced outputs differ by a nonzero multiple of the difference of the exchanged unit vectors.
\end{proof}

\section{One optimum for every symmetric loss}
Let $s(y)$ list the absolute coordinates in decreasing order. Write $r\preceq_w t$ if all descending partial sums of $r$ are bounded by those of $t$. Assume first that the supports are the bases of a matroid, with subsets permitted. Take any quadratic optimum $Y_*$ from Theorem A and write $v=s(Y_*)$, deterministic by Theorem B.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
For every unbiased permitted $Y$,
\[
 v\preceq_w \E s(Y).
\]
Consequently $Y_*$ minimizes $\E\Phi(|Y|)$ for every convex symmetric coordinatewise nondecreasing $\Phi$ on the nonnegative orthant. Moreover
\[
 \E\|s(Y)-v\|_2^2\le \E\|Y\|_2^2-\|v\|_2^2.
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Use $z_i$ from Theorem A. A basis maximizing $\sum z_i^2$ also maximizes $\sum h(|z_i|)$ for every nondecreasing $h$. One proof uses only edges. A vertex with no improving incident edge maximizes a linear functional, because its tangent cone is generated by the incident edges. On an exchange, a strict improvement in the transformed weights would strictly improve the squares.

For any nonnegative decreasing prices $\lambda_1,\ldots,\lambda_n$ we shall prove
\[
 \lambda^T v \le \E\lambda^T s(Y).
\]
To see the comparison transparently, first consider the increasing convex hinge $f(t)=(t-u)_+$, $u\ge0$. Put $I=\{i:|z_i|>u\}$. Write $B$ for a maximizing basis. Then
\[
 \sum_j(v_j-u)_+=\sum_{i\in I}|x_i|-u|B\cap I|
 \le \E\sum_j(s_j(Y)-u)_+ .
\]
Indeed every optimal basis uses the same number in $I$, and every permitted support uses at most that number. The inequality follows by restricting to $I$ and using $\E|Y_i|\ge |x_i|$.

To pass to partial sums before taking expectations, tie the hinge to the rank. Fix $m\le k$. Choose $u=v_m$. On $I$ use coefficient one, at ties $|z_i|=u$ use a common coefficient $\theta\in[0,1]$ making the sum of coefficients on $B$ equal to $m$, and below $u$ use zero. Every permitted support has coefficient sum at most $m$ by the same edge argument. Every basis of the maximizing face has coefficient sum $m$, since the multiset on these bases is fixed. Thus for these coefficients $c_i$,
\[
 \sum_{j\le m}v_j=\sum_i c_i|x_i|
 \le \E\sum_i c_i|Y_i|\le \E\sum_{j\le m}s_j(Y).
\]
When $u=0$ the weights on zero coordinates do not affect the identity. For $m>k$ use the total mass bound. Summation by parts proves the price inequality.

For completeness, any nonnegative vector weakly majorized by a decreasing vector $w$ lies in the downward closure of the convex hull of permutations of $w$. Otherwise a separating linear functional can be taken nonnegative by allowing arbitrary decreases, and sorting its prices gives a contradiction by rearrangement. Symmetry, monotonicity and Jensen applied to $w=\E s(Y)$ now give the loss claim. Finally use $\lambda=v$ and expand the square.
\end{proof}

\section{Unequal maximal supports}
Let $\mathcal I$ be any hereditary family covering $[n]$. Its permitted vectors have supports in $\mathcal I$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
A common optimum for the losses of Theorem C exists for every nonnegative input if and only if $\mathcal I$ is the family of independent sets of a matroid. In fact simultaneous optimality for squared Euclidean norm and squared total absolute mass suffices.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Use the polytope of maximal sets. Every such set $A$ is uniquely exposed by strictly positive weights, by assigning one on $A$ and a sufficiently small positive number elsewhere. Within the positive orthant any two generic exposing vectors can be joined by a polygonal path meeting one wall at a time. Indeed ties of three vertices lie in a finite union of subspaces of codimension at least two, since no three distinct zero-one vertices are collinear. Avoid these subspaces by choosing an intermediate point off the finitely many exceptional cones, and avoid lying along a wall. Thus the graph of edges exposed by positive weights connects all vertices.

On any such edge $A,B$ which is not a single exchange, both differences are nonempty and one has size at least two. As in Theorem B, perturb two weights on the larger side to expose this same edge with unequal square-root sums. For the midpoint input the quadratic optimum must mix the two restricted vectors equally. Its total absolute mass fluctuates. Yet an unbiased nonnegative output of constant mass exists by sampling singletons proportionally to the input. Jensen shows the two optima are incompatible.

Hence every positively exposed edge exchanges one element. Connectedness forces equal cardinality. Adding a common constant now exposes any edge by positive weights, and Theorem B applies. Conversely Theorem C gives simultaneous optimality.
\end{proof}
\Needspace{6\baselineskip}\section{Questions}
For an arbitrary hereditary support family, what is the smallest multiplicative loss in simultaneous approximation of all descending partial sums? Can this number be recovered from a local invariant of the exchange edges?

\end{document}